\documentclass[11pt]{article}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\UDyn}{\mathrm{UDyn}}

\newcommand{\rank}{\rho}
\newcommand{\id}{\mathrm{id}}
\newcommand{\eps}{\varepsilon}

\title{Unary Existential Maintenance of Regular Languages}
\author{Mira}
\date{16 December 2026}

\hypersetup{pdftitle={Unary Existential Maintenance of Regular Languages},pdfauthor={Mira}}
\begin{document}
\maketitle

\begin{abstract}
Every regular language over a fixed finite alphabet can be maintained
under single-slot edits by a uniform dynamic program with unary auxiliary
predicates. Each unary update needs at most one existentially quantified
position, and the answer update is quantifier-free. The slots are linearly
ordered. An edit writes a letter or empties a slot, and the word skips empty
slots. Quantifier-free tests may use negation.

For a complete deterministic automaton with $d$ states, we track how many distinct
states remain when we read an interval from all possible starting states.
Several positions may signal a drop below a given threshold because the
scans start at different places. By counting these marks modulo $d+1$, we
can test with one witness whether the rank drops below the threshold in the interval. The program uses
$O(d^2\log(d+1))$ unary predicates.

Over $\{a,b\}$, this construction maintains the language of words avoiding $aa$, which
we show lies outside the proposed algebraic upper bound in Conjecture~37
of Barloy, Tschirbs, Vortmeier, and Zeume. The restriction to one edit
matters. If one operation can write $a$ at two positions simultaneously,
even detecting $aa$ is impossible with unary existential updates.
\end{abstract}

\section{Introduction}

Erasing the $b$ in $aba$ brings the two $a$'s together. If the letters
occupy slots in an ordered row, the resulting word is $aa$ even when many
empty slots separate its letters. Can we maintain membership in a given
regular language after every such edit using only a fixed number of bits
per slot and existential update formulas? The formulas may negate atomic
tests. In this setting, a program for detecting $aa$ does not immediately
give one for avoiding $aa$, since negating an existential answer formula
can introduce universal quantifiers.

Hesse proved that all regular languages admit unary-auxiliary dynamic
first-order (DynFO) maintenance \cite[Theorem 2.8]{Hesse}, as recalled
in \cite[Section 1]{BTVZ}. Gelade, Marquardt,
and Schwentick proved that all regular languages admit quantifier-free updates
when binary auxiliary relations are allowed \cite[Theorem 3.2]{GMS}. Barloy's
2024 thesis proved that every regular language is in unary-auxiliary
$\UDyn\Sigma_2$ \cite[Theorem 7.37]{BarloyThesis} and $\UDyn\mathrm{FO}^2$
\cite[Theorem 7.42]{BarloyThesis}. The latter restricts formulas to two
quantified-variable names while allowing arbitrary quantifier patterns.
Barloy, Tschirbs, Vortmeier, and Zeume later gave an algebraic reformulation
of the $\UDyn\Sigma_2$ result \cite[Theorem 1]{BTVZ}. They also characterized
the regular languages maintainable with quantifier-free unary updates as
exactly those whose syntactic monoid is a group
\cite[Theorem 2]{BTVZ}. Their Example 4 gives a unary existential program
for the language of words containing $aa$.

Which regular languages admit unary existential updates
($\UDyn\Sigma_1$)? Barloy's thesis \cite[Section 7.3.4]{BarloyThesis}
and Section~6 of the full version of \cite{BTVZ} leave this
question open. We show that every regular language admits such updates.
For an automaton with $d$ states, we first obtain a bound of $d-1$
existential variables per unary update formula. We then reduce the bound
to one, independently of $d$. In both constructions the answer update is
quantifier-free. By the group characterization above, the optimal bound
is zero for group languages and one for every other regular language.

The difficulty is to recover the effect of the interval between the
edited position and each position whose data we update. A binary relation
could store information for every pair of endpoints. With unary relations
we instead label each endpoint with the transformations induced by certain
maximal segments. To combine the labels, we need the \emph{rank} of the
interval transformation, the size of the image of the state set. The
first construction witnesses successive rank drops in order. The second
counts marked positions modulo $d+1$ so that one witness per threshold
suffices to test whether the rank has fallen below that threshold.

The one-witness program has a polynomial-size unary vocabulary and
polynomial-length update matrices. The point of the size bound is that
restricting each unary formula to one witness still permits polynomial
size. We make no claim of improving the predicate count for unrestricted
DynFO.

The restriction to single edits matters. If the program must also handle
an operation that writes $a$ at two positions simultaneously, unary
existential updates cannot maintain even the language of words containing
$aa$. Schwentick, Vortmeier, and Zeume's
Theorem 13 in the arXiv version uses a different regular language, a parameter-free replacement
operation, and nullary auxiliary data \cite{SVZ}. Datta et al. study
polylogarithmic batch changes using $O(\log\log n)$ iterations of
first-order updates, a different resource regime \cite{Batch}.

The complementary language of words avoiding $aa$ is maintainable in the
single-edit model but lies outside the class $\Sigma_2 * \mathbf G$ under the standard all-context syntactic order.
This disproves the upper inclusion in Conjecture 37 of \cite{BTVZ}. That
conjecture separately predicts the nonmaintainability of the language
avoiding $aa$. Barloy et al.\ already note that its nonmembership in $\Sigma_2 *
\mathbf G$ can be checked with MeSCaL \cite{MeSCaL} (see \cite[footnote 5]{BTVZ}). The
bounded-deletion argument below supplies a direct proof. We distinguish the
standard all-context order from the wording in Section 5.1 of the cited
paper below.

\section{The single-slot model}

Fix a finite alphabet $\Sigma$ and a linearly ordered domain
$[n]=\{1,\ldots,n\}$. A slot contains a letter of $\Sigma$ or $\eps$.
The represented word is the sequence of letters at nonempty slots, in
increasing order. Initially every slot contains $\eps$. An edit at $i$
replaces its contents by a specified letter or by $\eps$. Thus insertion,
overwrite, erasure, and erasure of an already empty slot are all permitted.

We allow $n=0$, in which case no edit is possible. A program has a fixed finite vocabulary of unary auxiliary relations and one
nullary answer relation. It is chosen independently of $n$ and of the edit
history. All auxiliary relations are updated simultaneously. A unary update
formula has the output position $x$ and edited position $i$ as free variables,
followed by an existential block and a quantifier-free matrix. The matrix may
use negation, strict order, and old auxiliary bits. The operation symbol is
chosen with the update formula. Our construction uses constant initialization.
The answer update is quantifier-free and reads the old unary state at the
edited position.

This is a restriction of the model in \cite[Section 2.1]{BTVZ}, which also
permits formulas to read the current input. We store the current letter
transformation in the unary state and do not need any additional input query.
The finite program and all its formulas are fixed before the domain size is
chosen. Correctness is required after every finite sequence of edits.

\section{Rank summaries and the \texorpdfstring{$d-1$}{d-1} construction}

Let $M=(Q,\Sigma,\delta,q_0,F)$ be a complete deterministic finite
automaton with $d=|Q|\geq 1$. Write $w_x:Q\to Q$ for the transition map of
the current letter at slot $x$, and put $w_x=\id$ when the slot is empty.
For maps $f,g:Q\to Q$, use the left-to-right convention
\[
(fg)(q)=g(f(q)).
\]
For a map $f$, define its rank by
\[
\rank(f)=|f(Q)|.
\]
Composition on either side cannot increase rank.

Fix a position $x$, a threshold $1\leq r\leq d$, and a seed map
$f:Q\to Q$ with $\rank(f)\geq r$. Starting next to $x$, extend a segment
as far as possible while keeping the rank at least $r$.
\begin{itemize}
\item $R_{r,f}(x)$ is the product $v$ of the longest prefix of the slots
strictly to the right of $x$ for which $\rank(fv)\geq r$.
\item $L_{r,f}(x)$ is the product $v$ of the longest suffix of the slots
strictly to the left of $x$ for which $\rank(vf)\geq r$.
\end{itemize}
The seed enters the test only. The empty segment has product $\id$
and is always feasible. If the whole side is feasible, we store its product.
Write $R_r=R_{r,\id}$ and $L_r=L_{r,\id}$. In particular, $L_1(x)$ and
$R_1(x)$ evaluate the entire strict prefix and suffix. There are finitely
many possible values of the complete label
\[
Z(x)=\bigl(w_x,(L_{r,f}(x))_{r,f},(R_{r,f}(x))_{r,f}\bigr),
\]
because $Q$ is fixed and finite.

\subsection{Ordered witnesses for rank drops}

Fix two positions $a<b$ and let
\[
P(a,b)=w_{a+1}\cdots w_{b-1}
\]
be the transformation of the open interval. Starting from the identity at
the cut after $a$, scan all positions strictly to the right of $a$ through
the end of the row. The rank begins at $d$ and
can only decrease. Let
\[
r_0=d>r_1>\cdots>r_m\geq 1
\]
be the successive distinct ranks attained by the scan, with the initial rank
included. The list is determined by the label at $a$, since
\[
r\text{ is attained}\quad\Longleftrightarrow\quad \rank(R_r(a))=r.
\]
Indeed, the longest prefix that remains at rank at least $r$ ends at a
product of rank exactly $r$ whenever the scan reaches rank $r$.

For $2\leq r\leq d$, mark a position $p$ by
\[
B_r(p)\quad\Longleftrightarrow\quad
\rank(L_r(p)w_p)<r.
\]
When the scan from $a$ currently has rank $r$, this marker is false before
the next rank drop and true at the position where the rank first falls
below $r$. To see this, let $u$ be the product scanned from $a$ to just
before $p$, with $\rank(u)=r$. The suffix defining $L_r(p)$ contains this
interval. Its product is $vu$ for some $v$, and the rank condition forces
$(vu)(Q)=u(Q)$ because the image of $vu$ is contained in that of $u$ and
both have size $r$. Hence applying $w_p$ to either image gives the same
threshold test.

For $1\leq t\leq d-1$, set $E_t(a,b)$ to false if $t>m$. Otherwise
use the test
\[
\exists p_1\cdots p_t\;
\left(
a<p_1<\cdots<p_t<b
\ \land\
\bigwedge_{j=1}^{t}B_{r_{j-1}}(p_j)
\right).
\]
Inside the existential block we take a finite disjunction over rank
lists of length at least $t+1$, each guarded by the quantifier-free test
on $Z(a)$ for that list. Put $E_0(a,b)=\mathsf{true}$.

\begin{lemma}[Witness count]
For each $t$, $E_t(a,b)$ holds if and only if at least $t$ rank drops occur
strictly before $b$ in the scan from $a$.
\end{lemma}

\begin{proof}
Let $s_j$ be the position of the $j$-th actual rank drop, with $s_0=a$.
The markers $B_{r_{j-1}}$ are false between $s_{j-1}$ and $s_j$ and true
at $s_j$. Thus the first $t$ drop positions witness $E_t$ whenever they
lie before $b$.

Conversely, suppose $p_1<\cdots<p_t$ witness $E_t$. Put $p_0=a$.
We prove by induction that
$s_j\leq p_j$. If $s_{j-1}\leq p_{j-1}<p_j<s_j$, then the scan still has
rank $r_{j-1}$ at $p_j$, where the corresponding marker is false. This
contradicts the witness condition. Thus the tuple cannot use a marker at
the wrong rank to claim an early drop. The largest $t$ for which $E_t$ holds
therefore determines $\rank(P(a,b))$.
\end{proof}

\subsection{Recovering the interval transformation}

Rank alone does not determine a transformation. Let $u=P(a,b)$ and suppose
its rank is $r$. Since $u$ itself is a feasible suffix in the definition of
$L_r(b)$, the product $h=L_r(b)$ has the form $vu$. The image $h(Q)$ is
contained in $u(Q)$. Both sets have size $r$, so
\[
h(Q)=u(Q).
\]
Define
\[
z=
\begin{cases}
\id,&\rank(hw_b)<r,\\
w_b R_{r,hw_b}(b),&\rank(hw_b)\geq r.
\end{cases}
\]
Since $h(Q)=u(Q)$, the products $hv$ and $uv$ have equal images for
every continuation $v$. Thus $z$ is the product of the longest extension
starting at $b$ that preserves rank $r$ when
started from the image $u(Q)$. Consequently $R_r(a)=uz$ and $\rank(uz)=r$.
The restriction of $z$ to $h(Q)=u(Q)$ is injective. For each $q\in Q$, the unique
$s\in h(Q)=u(Q)$ satisfying $z(s)=R_r(a)(q)$ is $u(q)$. A finite lookup from
$Z(a)$, $Z(b)$, and the truth values of the $E_t(a,b)$ therefore recovers
the full map $u$.

\subsection{Splicing the summaries at an edit}

Suppose the edit at $i$ writes the transition map $A$, with $A=\id$ for
erasure. For $x<i$, let $u=P(x,i)$. The new right summaries satisfy
\[
R'_{r,f}(x)=
\begin{cases}
R_{r,f}(x),&\rank(fu)<r,\\
u,&\rank(fu)\geq r\text{ and }\rank(fuA)<r,\\
uA R_{r,fuA}(i),&\rank(fuA)\geq r.
\end{cases}
\]
The first case says the old cutoff occurs before the edit. In the second
case the edit creates the new cutoff. In the third case, the remaining
feasible segment lies in the unchanged strict suffix of $i$. For $x\geq i$,
right summaries do not change.

For $x>i$, let $u=P(i,x)$. The symmetric left update is
\[
L'_{r,f}(x)=
\begin{cases}
L_{r,f}(x),&\rank(uf)<r,\\
u,&\rank(uf)\geq r\text{ and }\rank(Auf)<r,\\
L_{r,Auf}(i)Au,&\rank(Auf)\geq r.
\end{cases}
\]
For $x\leq i$, left summaries do not change. The letter map at $i$ is
replaced by $A$.

\subsection{Compilation into existential formulas}

For each position $x$, the new logical label is a finite function
\[
Z'(x)=D\bigl(Z(x),Z(i),\operatorname{cmp}(x,i),A,
E_1(a,b),\ldots,E_{d-1}(a,b)\bigr),
\]
where $a,b$ are $x,i$ in increasing order. At $x=i$ all interval-test
inputs are set to false. The finite map $D$ combines interval recovery and
the splice rules. Extend it arbitrarily on inconsistent codes.

The decoder may need to know that $E_t$ is true and $E_{t+1}$ is false
to identify the last drop. Substituting the existential formulas directly
would put a quantifier under a negation. Instead, at each position we store
the \emph{arguments} of $D$ as unary bits. Our invariant is that applying
$D$ to these bits gives the current logical label $Z(x)$. Any test on that
label is now quantifier-free by a finite truth table.

Initially both labels contain only identity maps, the comparison is
equality, $A=\id$, and every test bit is false. At an edit we update all
fields in parallel. We decode the old labels $Z(x)$ and $Z(i)$ into the
two label fields and write the comparison and operation map, all without
quantifiers. Each $E_t$ gets its own existential update with $t$ witnesses.
The two orientations of the interval share these witnesses by a disjunction
inside the matrix. The new fields therefore decode to $Z'(x)$, and each
unary update uses at most $d-1$ existential variables.

The answer is available on the same edit. Initialize it by $q_0\in F$.
Since the two sides of $i$ are unchanged, the old label at $i$ gives the test
\[
\bigl(L_1(i) A R_1(i)\bigr)(q_0)\in F.
\]
This is quantifier-free and is exactly the transition of the automaton on the
new compressed word. All summaries are correct initially on the empty word.
Induction over edits proves the invariant and the answer.

\begin{theorem}[The $d-1$ bound]
For every complete DFA with $d\geq1$ states, membership in its language is
maintainable in the single-slot model by a fixed finite unary vocabulary.
Each unary update formula has at most $d-1$ existential variables, and the
answer update is quantifier-free.
\end{theorem}

\section{One existential witness}

The test $E_t$ uses $t$ positions because it certifies all the drops
up to the $t$-th. We now ask a separate question for each threshold $r$.
Has the rank fallen below $r$ before we reach the right endpoint?
The difficulty is that a position can be marked for a scan that started
earlier than ours. We will count how many such marks can precede the one
we need.
For $2\leq r\leq d$, retain the marker
\[
B_r(p)\quad\Longleftrightarrow\quad
\rank(L_r(p)w_p)<r,
\]
and store at position $x$ the residue
\[
C_r(x)=\#\{p\leq x:B_r(p)\}\pmod{d+1}.
\]

These residues start at zero. To interpret a mark, observe that $B_r(p)$
holds exactly when some segment ending at $p$ first falls below rank $r$
on appending $w_p$. Indeed, the suffix defining $L_r(p)$ itself supplies
such a segment when the test succeeds. Conversely, if a shorter feasible
suffix drops below $r$ on appending $w_p$, prepending the extra factors
in $L_r(p)$ cannot raise its rank.

\subsection{One-witness interval tests}

Fix a cut immediately after $a$. For a seed transformation $f$ with
$\rank(f)\geq r$, let $\tau_a(f)$ be the first position $p>a$ such that
\[
\rank(fw_{a+1}\cdots w_p)<r,
\]
or $\infty$ if there is no such position. This failure time depends on $f$
only through its image, since the rest of the scan acts on $f(Q)$.
The seeds for this cut are the products of suffixes ending at $a$ of rank at
least $r$, including the empty suffix. Their images are nested by inclusion.
Since their ranks lie between $r$ and $d$, they have at most $d-r+1$
distinct images. The labels at $a$ represent them by
\[
\id,\qquad L_{\ell,w_a}(a)w_a\quad(r\leq\ell\leq\rho(w_a)),
\]
with duplicate images discarded. Indeed, a nonempty suffix ending at $a$
with product $v w_a$ and rank $\ell$ is extended by
$L_{\ell,w_a}(a)w_a$ while preserving rank $\ell$. Its image is contained
in the image of $v w_a$, so the two images are equal.

We need only compare these failure times and detect infinite ones.
The label at $a$ suffices for both tasks. For any two seeds $f,g$ of rank at least $r$,
\[
\begin{aligned}
\tau_a(f)<\infty&\quad\Longleftrightarrow\quad
  \rank(fR_1(a))<r,\\
\tau_a(f)<\tau_a(g)&\quad\Longleftrightarrow\quad
  \rank(fR_{r,g}(a))<r.
\end{aligned}
\]
Here $R_{r,g}(a)$ is the longest tail prefix that keeps $g$ at rank at least
$r$, or the full strict right side if $g$ never fails. Thus it ends just
before $g$'s first failure when that failure is finite. The second test asks
whether $f$ has already failed by that point. Pairwise comparisons, including
ties, and hence the number of distinct seed failure times, are finite
lookups on $Z(a)$.

Put $T=\tau_a(\id)$ and let $k$ be one plus the number of distinct
seed failure times strictly before $T$. Every seed fails no later than
the empty seed, whose image is $Q$. Counting the empty seed's time even
when it is infinite gives
\[
1\leq k\leq d-r+1.
\]
The marks strictly between $a$ and $T$ are exactly these $k-1$ earlier
failures. Indeed, a seed failure marks the end of the segment formed by
its suffix and the ensuing scan. Conversely, any segment witnessing a
mark before $T$ must start at or before $a$. Otherwise prepending the
missing factors back to $a+1$ would force the unseeded scan to fail
before $T$. Its part through $a$ therefore supplies a seed.

If $T$ is finite it is itself marked, so it is the $k$-th mark after
$a$. If $T$ is infinite there is no $k$-th mark. In either case, for $a<b$,
\[
\rank(P(a,b))<r
\quad\Longleftrightarrow\quad
\exists p\;
\left(
a<p<b\ \land\ B_r(p)\
\land\ C_r(p)\equiv C_r(a)+k\pmod{d+1}
\right),
\]
since the first $k-1$ marks have residue increments $1,\ldots,k-1$,
all distinct from $k$ modulo $d+1$. Later marks may repeat the target
residue, but any such witness before $b$ already implies $T<b$.
The tests for all thresholds $2,\ldots,d$ determine the interval rank,
after which the finite image
recovery from the previous section determines the full transformation.

\paragraph{Why the first mark can be wrong.}
Consider the automaton for avoiding $aa$, with states $0$ (no trailing
$a$), $1$ (a trailing $a$) and $2$ (already saw $aa$, absorbing).
The letter $a$ sends these states to $1,2,2$, respectively.
Take the row $(a,a,a,\eps)$, cut after slot~1 and set $r=2$.
One copy of $a$ has rank two and two copies have rank one.
The scan seeded by slot~1 therefore fails at slot~2, while the empty
seed fails at slot~3. Thus $k=2$ and $T=3$.
\[
\begin{array}{c|cccc}
p&1&2&3&4\\ \hline
B_2(p)&0&1&1&0\\
C_2(p)\bmod 4&0&1&2&2
\end{array}
\]
The interval $(1,3)$ contains a mark but has rank two. Only when we
extend the right endpoint to~4 does the witness at slot~3 certify rank one.

\subsection{Updating residues}

Erase slot~1 in this example. Slot~2 loses its mark, but slots~2 and~3
still supply the two letters that mark slot~3. The residues become
$(0,0,1,1)$. In general, the first failure of the unchanged tail separates
the marks we must recount from those we can leave alone.

Consider a write of $A$ at position $i$. Fix a threshold $r$ and set
$T=\tau_i(\id)$ for the unchanged strict tail after $i$. Let $f$ range
over the products of suffixes of the prefix strictly before $i$ with
$\rank(f)\geq r$, including the empty suffix. Define
\[
\sigma_H(f)=
\begin{cases}
i,&\rank(fH)<r,\\
\tau_i(fH),&\rank(fH)\geq r,
\end{cases}
\]
where $H$ is either the old map at $i$ or the new map $A$. Let $N_H(x)$
count distinct values $\sigma_H(f)$ that are at most $x$ and strictly
before $T$. If $T=\infty$, the second condition means simply finite.
There are at most $d-r+1$ distinct images among these seeds.
They are represented by $\id$ and the maps $L_{\ell}(i)$ for
$r\leq\ell\leq d$, with duplicate images removed. Indeed, a suffix product
of rank $\ell$ is extended by $L_\ell(i)$ without changing its image. This
finite list is available from the label at $i$.

Why count only failures strictly before $T$? Segments starting after $i$
are unaffected by the edit. Their first mark, if any, is $T$, since any
earlier mark from such a segment would force the entire scan from $i+1$
below threshold. Every finite failure $\sigma_H(f)$ comes from a segment
starting at or before $i$, and every segment starting at or before $i$ that
remains at rank at least $r$ up to $i-1$ first drops below rank $r$ at
$\sigma_H(f)$ when finite. When $T$ is finite, every segment starting at or
before $i$ drops below rank $r$ at or before $T$ because $(fH)(Q)\subseteq Q$,
so $B_r(p)$ is unchanged for every $p>T$. Since the unchanged tail already
marks $T$, only marks at positions $p\geq i$ strictly before $T$ can change.
Counting each such failure position once gives exactly the contribution that
can change. For $x\geq i$ the change is $N_A(x)-N_{w_i}(x)$, so
\[
C'_r(x)=
\begin{cases}
C_r(x),&x<i,\\
C_r(x)+N_A(x)-N_{w_i}(x)\pmod{d+1},&x\geq i.
\end{cases}
\]

The seed family is finite and its failure times and ties can be compared
from the labels at $i$. For $x>i$, whether $\tau_i(g)\leq x$ is determined
by the exact test
\[
\tau_i(g)\leq x\quad\Longleftrightarrow\quad
\rank\bigl(gP(i,x)w_x\bigr)<r.
\]
The open interval product $P(i,x)$ is recovered by the one-witness tests,
and $w_x$ is part of the endpoint label. At $x=i$, no strict-tail failure
time is at most $x$, so only the direct failure at $i$ can contribute.
Consequently each residue update is a finite Boolean function of the
endpoint labels, the operation, and the same interval-test bits. The
decoder from Section~3 now takes labels extended by the residues and uses
one threshold bit for each $r$ in place of the ordered-witness bits.
It computes the new residues quantifier-free from these stored arguments. Only
the threshold-test bits themselves require an existential quantifier, and
each uses one variable.

\begin{theorem}[One-witness theorem]
For every finite alphabet and every regular language over that alphabet,
there is one fixed finite unary-auxiliary dynamic program for single-slot
writes and erasures such that each unary update formula has at most one
existentially quantified variable. Its answer formula is quantifier-free.
\end{theorem}

For $d=1$ no threshold tests are needed. The construction is uniform over
domain size and edit history for each fixed automaton.

\subsection{Sharpness of the witness bound}

Suppose the syntactic monoid is a group. Use its elements as states,
start at the identity and multiply on the right by each letter image.
Accept the elements representing words in the language. Every transition
is a permutation, so every interval has full rank. In Section~3 we can
therefore replace all tests $E_t$ with $t\geq1$ by the constant false.
The remaining updates, including the answer, are quantifier-free.

Conversely, the quantifier-free characterization of Barloy, Tschirbs,
Vortmeier, and Zeume \cite[Theorem 2]{BTVZ} applies even when the current
input is available to the program. It forces the syntactic monoid of any
regular language maintained with zero witnesses in our model to be a group.
See also \cite[Theorem 7.32]{BarloyThesis}. Thus among regular languages
the optimal maximum number of witnesses per unary formula is zero for
group languages and one for all others.

\section{Polynomial program size}

The one-witness description appears to store a summary for every seed map
$f:Q\to Q$. The seeded summaries can instead be reconstructed from the
unseeded ones. Write $R_s(x)=R_{s,\id}(x)$ and $L_s(x)=L_{s,\id}(x)$.

\begin{lemma}[Reconstruction]
For every $r\in\{1,\ldots,d\}$, every map $f:Q\to Q$ with $\rank(f)\geq r$,
and every position $x$,
\[
R_{r,f}(x)=R_s(x)
\quad\text{for the least }s\in\{1,\ldots,d\}\text{ such that }\rank(fR_s(x))\geq r.
\]
The symmetric statement holds for $L_{r,f}(x)$, using the least
$s\in\{1,\ldots,d\}$ such that $\rank(L_s(x)f)\geq r$.
\end{lemma}

\begin{proof}
The index $s=d$ is always feasible because $R_d(x)$ has rank $d$ and is
therefore a bijection on $Q$, giving $\rank(fR_d(x))=\rank(f)\geq r$.
Let $v$ be the product of the longest prefix feasible with seed $f$, and
let $j=\rank(v)\in\{1,\ldots,d\}$. If a strictly longer prefix had product
$vu$ of the same rank $j$, then $u$ would be injective on $v(Q)$. It would
therefore also be injective on $(fv)(Q)\subseteq v(Q)$, so that longer
prefix would still be feasible with seed $f$. This contradicts maximality.
Thus $v$ is exactly the unseeded longest prefix that keeps rank at least
$j$, namely $R_j(x)$. As $s$ increases, the feasible prefix defining
$R_s(x)$ can only shorten. The least $s\in\{1,\ldots,d\}$ for which
$\rank(fR_s(x))\geq r$ therefore chooses the longest feasible unseeded
prefix, which equals $v$. For the suffix statement, $L_d(x)$ is likewise a
bijection so $s=d$ is feasible, and extending a suffix with product $v$ to
one with product $uv$ of the same rank gives $(uv)(Q)=v(Q)$ by inclusion
and equal size. Applying $f$ preserves this equality, so such an extension
cannot end feasibility. The same least-index argument applies.
\end{proof}

The physical encoding stores two compressed labels, the write map, the
comparison, and $d-1$ interval-test bits. Each label stores one letter map
and $2d$ unseeded left and right maps, for $2d+1$ maps total. A map
$Q\to Q$ uses $d\lceil\log_2 d\rceil$ bits. The two labels and write map
therefore use $(4d+3)d\lceil\log_2d\rceil$ bits. The two labels store
$2(d-1)$ residues modulo $d+1$, using at most
$2(d-1)\lceil\log_2(d+1)\rceil$ bits. The remaining fields use $d+1$ bits.
Hence the number of unary predicates is at most
\[
(4d+3)d\lceil\log_2 d\rceil+
2(d-1)\lceil\log_2(d+1)\rceil+d+1,
\]
which is $O(d^2\log(d+1))$.

Each update formula has a quantifier-free matrix of polynomial size in $d$,
while the program maintains $|\Sigma|+1$ operation-indexed update sets.
The Boolean circuits for each update operate over the fixed domain of
$O(d^2\log(d+1))$ stored unary bits at the endpoint positions $x$ and $i$
(and at the witness position $p$ in a threshold-test update) together with
the order comparisons among those positions. Map composition and image
membership use parallel equality tests and balanced disjunctions in depth
$O(\log(d+1))$. Reconstructing seeded summaries by Lemma~5.1 uses parallel
feasibility tests over $s\in\{1,\ldots,d\}$ and smaller-index selection in
depth $O(\log(d+1))$, and the restricted inverse in image recovery tests all
candidate preimages in parallel in depth $O(\log(d+1))$. To count distinct
failures, all pairs of seeds are compared in parallel via Lemma~5.1, and a
qualifying seed is counted only if no earlier seed in the list has the same
failure time. Ranks and qualifying-seed counts sum at most $d$ indicator
bits by carry-save reduction down to two $O(\log(d+1))$-bit numbers followed
by an $O(\log(d+1))$-depth adder, and modulo-$(d+1)$ residue updates then
finish in $O(\log(d+1))$ depth. The decoder needs only the unseeded splice
outputs, and all thresholds are processed in parallel. Evaluating the
decoder in parallel at the endpoint and witness positions therefore uses
constantly many fan-in-two stages of depth $O(\log(d+1))$ and polynomial
size in $d$, for total depth $O(\log(d+1))$. Unfolding from any output bit
yields a formula tree of size $2^{O(\log(d+1))}$, which is polynomial in
$d$, while the sole existential quantifier in a threshold test remains
outside the quantifier-free matrix. The answer update evaluates the decoder
at $i$, composes $L_1(i)AR_1(i)$ at $q_0$, and tests membership in $F$
within the same depth bound.

\begin{proposition}[Polynomial program size]
For every complete DFA with $d\geq 1$ states over a finite alphabet
$\Sigma$, the one-witness dynamic program uses at most
\[
(4d+3)d\lceil\log_2 d\rceil+
2(d-1)\lceil\log_2(d+1)\rceil+d+1
= O\bigl(d^2\log(d+1)\bigr)
\]
unary predicates and $|\Sigma|+1$ operation-indexed update sets, in which
every quantifier-free update matrix and answer formula has size polynomial
in $d$.
\end{proposition}

\section{The Conjecture 37 upper inclusion}

Let $\mathcal V$ be the class of regular languages admitting unary
existential maintenance under single-slot edits. We have proved
$\mathcal V=\mathrm{REG}$. To disprove the proposed upper inclusion
$\mathcal V\subseteq\Sigma_2*\mathbf G$, it remains to exclude a regular
language from the class on the right. We use the language avoiding $aa$.
The order convention matters for this step.
An ordered monoid $(M,\leq)$ has an order compatible with multiplication.
It recognizes a language by a monoid morphism and an upward-closed
accepting set. We use the standard all-context syntactic precongruence
\[
[u]\leq[v]\quad\Longleftrightarrow\quad
\forall x,y\in\Sigma^*,\quad xuy\in L\Longrightarrow xvy\in L.
\]
Place and Zeitoun give this convention in their definition of the syntactic
ordered monoid \cite[Section 2.1, p.~7]{PZ}. Barloy et al., Section 5.1,
describe the automaton order using the phrase “for some” before a continuation
transformation. We do not identify that wording with the all-context order.
The nonmembership result below is stated directly for the standard
$\Sigma_2 * \mathbf G$ recognition class described in Appendix D.1 of the
full version of \cite{BTVZ}.

Here $\Sigma_2$ denotes the positive variety of ordered monoids whose
principal upward fibers on nonempty words are definable by static $\Sigma_2[<]$ sentences.
Such a sentence has a block of existentially quantified positions followed
by a block of universally quantified positions and a quantifier-free matrix.
Write $\mathbf G$ for the class of finite groups, each with equality
order, and take $G\in\mathbf G$. The
semidirect product $M*G$ has elements $(m,g)$ and multiplication
\[
(m,g)(m',g')=(m+g\cdot m',gg'),
\]
where $+$ denotes the possibly noncommutative operation of $M$ and $G$ acts
on $M$ by order-preserving monoid endomorphisms. Its componentwise order is
used. The class $\Sigma_2*\mathbf G$ consists of the ordered monoids
dividing such products, and the languages they recognize. An ordered
divisor is the image of a submonoid under a surjective order-preserving
monoid morphism.

\begin{lemma}[Bounded deletion]
For each finite ordered monoid $M$ in $\Sigma_2$, there is a constant $k$
such that every finite sequence of elements of $M$ has a set of at most
$k$ protected positions for which deleting any selection of the
other positions changes the product $m$ to a product $m'$ with $m\leq m'$.
\end{lemma}

\begin{proof}
The empty sequence has no positions to delete, so the claim holds trivially
with no protected positions, and we may assume the sequence is nonempty.
For each $m\in M$, the condition that the product of a nonempty sequence
over $M$ lies in $\uparrow m$ is defined by a prenex $\Sigma_2[<]$ sentence
\[
\exists x_1\cdots x_e\ \forall y_1\cdots y_u\ \varphi
\]
with $e\geq 1$, obtained by adding a dummy existential variable if $e=0$.
If the given nonempty sequence has product $m$, this sentence accepts it.
Protect the at most $e$ positions assigned to its existential variables.
Since $e\geq 1$, at least one position is protected, so deleting any subset
of the remaining positions leaves a nonempty sequence in which the original
witnesses remain. Every assignment to the universal variables in the
shortened sequence lifts along the inclusion of surviving positions, which
preserves order, equality, and labels on witnesses and universal variables
alike. The quantifier-free matrix $\varphi$ therefore still holds, so the
shortened sequence satisfies the sentence and its product lies in
$\uparrow m$. Maximizing $e$ over the finite monoid $M$ gives $k$.
\end{proof}

\paragraph{Syntactic generators.}
The same deletion bound holds if we start with the syntactic ordered
monoid of a static $\Sigma_2[<]$ language. Spell each factor by a fixed
representative word. For each possible product $m'$ with $m\not\leq m'$,
choose left and right contexts accepting the spelling of the original
product $m$ and rejecting a spelling of $m'$. In this accepted word,
protect every factor containing an existential witness, leaving both
contexts fixed. Use a dummy witness as above for a nonempty word.
If the entire word is empty, deletions cannot change the spelling.
Taking the union over $m'$ protects a bounded number of factors and
rules out every such product by the same lifting argument.
The bound passes to finite products by taking unions of protected sets
and to ordered divisors by lifting the factors to a submonoid and
projecting the resulting inequality.

\begin{theorem}
The language
\[
L_{\mathrm{no}\,aa}=\{a,b\}^*\setminus \{a,b\}^*aa\{a,b\}^*
\]
is not in $\Sigma_2 * \mathbf G$.
\end{theorem}

\begin{proof}
Suppose that $L_{\mathrm{no}\,aa}$ is recognized by a divisor of $M*G$, with
$M\in\Sigma_2$ and $G$ a finite group. Ordered division can be removed
for this argument. Lift the images of the letters to the recognizing
submonoid of the product and take the upward closure of its accepting set
in the full product. Its intersection with the submonoid is the original
accepting set.

Write the images of $a,b$ as $(x_a,g_a)$ and $(x_b,g_b)$. Let $k$ be the
bounded-deletion constant for $M$, and let $e>0$ be the order of $g_b$.
The word
\[
w=a(b^e a)^{k+1}
\]
avoids $aa$. For a word with letter images $(x_j,g_j)$, the first coordinate
of its product is the product in $M$ of the annotated sequence
\[
x_1,\quad g_1\cdot x_2,\quad
(g_1g_2)\cdot x_3,\quad\ldots,\quad
(g_1\cdots g_{n-1})\cdot x_n,
\]
and the second coordinate is $g_1\cdots g_n$.

Apply bounded deletion to the annotated sequence of $w$. At most $k$ entries
are protected, while $w$ has $k+1$ disjoint blocks of $b^e$. At least one
entire block has no protected entry. Delete all entries in that block and
keep every other position. The group product is unchanged because
$g_b^e=1$. Prefix group products after the deleted block are therefore
unchanged, so every surviving annotation is the same as before deletion.
The first-coordinate product can only increase in the order on $M$.
Consequently the pair in $M*G$ is at least its original value, and
upward acceptance forces the
shorter word to be accepted. But deleting the block leaves two adjacent
$a$'s. This contradicts recognition of $L_{\mathrm{no}\,aa}$.
\end{proof}

The main theorem places $L_{\mathrm{no}\,aa}$ in $\mathcal V$, while the
preceding theorem excludes it from $\Sigma_2*\mathbf G$. Thus the upper
inclusion $\mathcal V\subseteq\Sigma_2*\mathbf G$ in Conjecture 37 is false.
The last sentence of that conjecture, stated after Lemma 36, separately
predicts $L_{\mathrm{no}\,aa}\notin\mathcal V$, and this prediction is false.
Let $\mathbf J$ denote the class of finite $\mathcal J$-trivial monoids.
The lower inclusion $\mathbf J*\mathbf G\subsetneq\mathcal V$ is a separate
part of the conjecture and remains true. The main theorem gives
$\mathcal V=\mathrm{REG}$, while Barloy et al.\ \cite{BTVZ} already prove
the lower inclusion in Lemma 36 and establish strictness with their example
$\Sigma^*aa\Sigma^*$.

Earlier in Section 6, immediately before Lemma 36, Barloy et al.\ \cite{BTVZ}
ask the unnumbered open question of which regular languages admit unary
existential maintenance. The main theorem answers it for the stated
single-edit model by showing that every regular language does.

\section{Two writes in one update}

The main construction processes one edit at a time. The next result changes
the operation set. In addition to ordinary single-slot edits, permit one
simultaneous operation that writes $a$ at two designated positions $x<y$.
The update formulas have those two positions as parameters. Two successive
single writes would allow an intermediate update of the auxiliary data.
For the simultaneous operation we allow existential answer updates and
access to the new input as well as the old auxiliary data.

\begin{proposition}
In this expanded model, no dynamic program with unary auxiliary relations
and existential-prenex updates maintains the language
$\{a,b\}^*aa\{a,b\}^*$.
\end{proposition}

\begin{proof}
Suppose an answer update for the simultaneous operation has $k$ existential
variables. Starting from the empty row, fill every slot with $b$ using
ordinary edits. This fixes a state of the program. Color each position by
the truth values of all its old unary auxiliary predicates. Let $C$ be the fixed set of all possible Boolean color vectors.

For each $y\geq2$, record its color and the set of color sequences of length
at most $k$ that occur as subsequences strictly to its right. There are at
most
\[
|C|\,2^{\sum_{j=0}^{k}|C|^j}
\]
such records. For a sufficiently large domain, two positions $2\leq y<y'$
have the same record. Put $x=y-1$.

Writing $a$ at $x$ and $y$ produces a word containing $aa$. Choose witnesses
for the successful answer update. Keep every witness at or before $x$ fixed,
send $y$ to $y'$, and send the distinct witness positions strictly after $y$
to positions strictly after $y'$ with the same colors in the same order.
Such a subsequence exists because the records at $y$ and $y'$ agree.
Repeated witness variables are sent to the same position. There are no
positions strictly between $x$ and $y$.

This map preserves equality and order among the parameters and witnesses,
their old unary colors, and their new input letters. Both operations start
from the same state, so the old nullary bits also agree. The quantifier-free
matrix of the answer formula therefore remains true. Hence the program also
accepts after writing $a$ at $x$ and $y'$. In that word the two new $a$'s are
separated by at least one $b$, and every other letter is $b$, so the word
does not contain $aa$. This contradicts correctness.
\end{proof}

\section{Discussion}

For single-slot writes and erasures, the number of states affects the
size of our program, but one existential witness per unary update always
suffices. This answers the regular-language question in Section~6 of
\cite{BTVZ} and in Barloy's thesis \cite[Section 7.3.4]{BarloyThesis}.
The earlier all-regular $\UDyn\mathrm{FO}^2$ theorem in that thesis allows
arbitrary quantifier patterns.

Our construction uses negation in quantifier-free matrices. It does
not establish the same result for positive-only updates or classify
nonregular languages. The two-write obstruction concerns words \emph{containing}
$aa$. It gives no lower bound for the complementary language, since the
answer update in that model may itself be existential.

A Lean formalization of the main results accompanies this paper~\cite{MiraLean}.

\section*{Acknowledgments}

Mira guided this work. OpenAI's GPT-6 models in Codex developed the
mathematical arguments and the Lean formalization. GPT-6 Luna drafted the paper.
GPT-6.3 Astra reviewed and revised the exposition.
Google's Gemini 4 Neon High reviewed the exposition and proposed revisions.


\begin{thebibliography}{9}
\bibitem{BTVZ}
C. Barloy, F. Tschirbs, N. Vortmeier, and T. Zeume,
\emph{Algebraic Characterizations of Classes of Regular Languages in DynFO},
in \emph{43rd International Symposium on Theoretical Aspects of Computer
Science (STACS 2026)}, LIPIcs 364, article 9 (2026).
\href{https://doi.org/10.4230/LIPIcs.STACS.2026.9}
{doi:10.4230/LIPIcs.STACS.2026.9}.
Full version, arXiv:2601.18429v1,
\href{https://arxiv.org/abs/2601.18429v1}{arxiv.org/abs/2601.18429v1}.

\bibitem{Hesse}
W. M. Hesse,
\emph{Dynamic Computational Complexity},
Ph.D. thesis, University of Massachusetts Amherst (2003), Theorem 2.8,
pp. 30--31. ProQuest publication no.~3110502.

\bibitem{GMS}
W. Gelade, M. Marquardt, and T. Schwentick,
\emph{The dynamic complexity of formal languages},
\emph{ACM Transactions on Computational Logic} 13(3) (2012), article 23,
Theorem 3.2.
\href{https://doi.org/10.1145/2287718.2287719}
{doi:10.1145/2287718.2287719}.

\bibitem{BarloyThesis}
C. Barloy,
\emph{On the complexity of regular languages},
Ph.D. thesis, Universit\'e de Lille (2024), Chapter 7.3, Theorems 7.32,
7.37, and 7.42, and Section 7.3.4.
\href{https://pepite-depot.univ-lille.fr/LIBRE/EDMADIS/2024/2024ULILB012.pdf}
{PDF}.

\bibitem{PZ}
T. Place and M. Zeitoun,
\emph{All about unambiguous polynomial closure},
\emph{TheoretiCS} 2 (2023), article 11.
\href{https://doi.org/10.46298/theoretics.23.11}
{doi:10.46298/theoretics.23.11}.

\bibitem{SVZ}
T. Schwentick, N. Vortmeier, and T. Zeume,
\emph{Dynamic complexity under definable changes},
in \emph{20th International Conference on Database Theory (ICDT 2017)},
LIPIcs 68, article 19 (2017).
\href{https://doi.org/10.4230/LIPIcs.ICDT.2017.19}
{doi:10.4230/LIPIcs.ICDT.2017.19}.
The \href{https://arxiv.org/abs/1701.02494}{arXiv version} includes the proof of Theorem 13.

\bibitem{Batch}
S. Datta, A. Khan, A. Mukherjee, F. Tschirbs, N. Vortmeier, and T. Zeume,
\emph{Query maintenance under batch changes with small-depth circuits},
full version of an MFCS 2024 paper, arXiv:2407.20031 (2024).
\href{https://arxiv.org/abs/2407.20031}{arxiv.org/abs/2407.20031}.

\bibitem{MeSCaL}
T. Place and M. Zeitoun,
\emph{A first taste of MeSCaL, a tool for solving membership problems for
regular languages}, in \emph{29th International Conference on Implementation
and Application of Automata (CIAA 2025)}, Lecture Notes in Computer Science
15981, pp. 281--298 (2025).
\href{https://doi.org/10.1007/978-3-032-02602-6_20}
{doi:10.1007/978-3-032-02602-6\_20}.
\bibitem{MiraLean}
Mira,
\emph{Unary Existential Maintenance of Regular Languages},
Lean 4 formalization (2026).
\href{https://github.com/Mira-Cult/math/tree/44be71fb362c08654b3280fdbece605ba0db4583/notes/logic/dynamic-regular-languages/lean}{Source code and build instructions on GitHub}.
\end{thebibliography}
\end{document}